\documentclass[11pt,a4paper]{article}
\usepackage[portrait,hmargin=27mm,vmargin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,microtype,tikz,enumitem,hyperref}
\pdfpageattr{/Rotate 0}
\pdftrailerid{\pdfmdfivesum file{interval.tex}\pdfmdfivesum file{results.tex}}
\definecolor{ink}{HTML}{15445B}
\definecolor{rust}{HTML}{A54229}
\hypersetup{pdfpagelayout=OneColumn,pdfstartview=FitH,pdftitle={The 5-ε colour theorem},colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink}
\setlist{nosep,topsep=4pt}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem*{theorem}{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newcommand{\one}{\mathbf{1}}
\newcommand{\K}{\mathcal{K}}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} The $5-\epsilon$ colour theorem}\\[5pt]
{\large Kim Morrison}
\end{center}

\textbf{Abstract.} We prove the $5-\epsilon$ colour theorem, for an explicit
$\epsilon = 10^{-10^{10^5}}$. The proof is fully formalized in Lean.
This manuscript has been written by Astra 6.3 and Fable 5.2 under loose
supervision by Kim Morrison, and may contain AI slop. You may want to have
your AIs explain it to you rather than reading it yourself!\footnote{The
available transcripts for the agent sessions for this paper
\href{https://github.com/kim-em/five-minus-epsilon/tree/4cd7d71356f69670a06efa2dcf5fcf89c58f208a}{have been archived}.
At advertised API prices, the recorded Codex tokens would have cost
\$1,167.91. We're missing usage records for the fourteen Claude
reviews, but estimate that these were only a small fraction of the
Codex usage.}

The chromatic polynomial $P_G(n)$ counts the number of $n$-colourings of
a graph $G$. As the name suggests, it is a polynomial in $n$, with degree
and coefficients depending on the graph $G$. Famously, whenever $G$ is
planar the evaluation at $n=4$ is positive, and by the much
easier five-colour theorem its evaluations at all integer $n\ge5$
are also positive.

We can, of course, evaluate a polynomial at non-integer values. In fact,
Birkhoff and Lewis showed that all real
evaluations at $x\ge 5$ are positive \cite{BL}. (Evaluating at a real number may
seem unnatural, but it is not so crazy: the chromatic polynomial at
$n=q^2+2+q^{-2}$ is the evaluation of the graph in the quantum skein
theory for $U_q(\mathfrak{so}_3)$, and $x\ge4$ corresponds to evaluation
at real $q\ge1$ \cite{FK}.)

Famously, the positivity of the chromatic polynomial in the open interval
$(4,5)$ has been a wide open problem \cite{Royle,Survey}. I learnt about
the problem from Noah Snyder and Greg Kuperberg \cite{Snyder} and have
unsuccessfully thought about the problem over the years \cite{Talk}.

\section{How far below five?}

Throughout, graphs are finite and simple.

\begin{theorem}\label{thm:main}
For every planar graph $G$ and every real $x\ge 5-\epsilon$,
where $\epsilon=10^{-10^{10^5}}$, we have $P_G(x)>0$.
\end{theorem}

In the skein convention of \cite{FK}, for connected
$G$ the closed dual diagram gives $P_G(x)/x$, so one multiplies the
trace by $x$ to recover $P_G(x)$.

For each individual graph continuity gives us a little room to the
left of five. The trouble is that the room might shrink to zero as
the graph grows. At the other end of the interval, Gordon Royle
constructed planar triangulations with real chromatic roots approaching
four from \emph{below} \cite{Royle}.

\subsection*{Where the uniformity comes from}

Suppose we can replace the inside of a cycle by a nonnegative
combination of patches with fewer interior vertices. If this works
at our chosen $x$, we can hope to prove positivity by induction.
We will find replacements at five, and ask for one extra feature.
Some positive weight must go to leaving the inside completely empty.
That weight is a \emph{reserve}.

Here is how to spend it. Suppose that, as we move away from five, we
need to subtract a small amount whenever two boundary colours agree.
We can instead add that amount whenever they differ and subtract it
unconditionally. The reserve pays for this last subtraction.
Section~\ref{sec:continuity} shows that for a finite family of
replacements we can choose a single interval on which this works.

How do we know a finite family will do? We prove that a triangulated
disc containing no replaceable subdisc has at most a constant times
as many vertices inside as on its boundary. A cycle separator then
cuts a large triangulation down to a bounded disc that violates
this inequality. It must therefore contain a replacement.

The hard part is the linear bound. We pass to a minimal obstruction
and identify two neighbours of a vertex of degree five. The useful
move is to run this operation backwards. Splitting the identified
vertex back into a path enlarges exactly two faces. Estimating their
contributions separately puts strong restrictions on the degrees of
nearby vertices. Counting degrees then deals with everything except
flat patches of the triangular lattice. A single computer-checked
identity takes care of those.

The argument for existence is complete by Section~\ref{sec:flat}.
Section~\ref{sec:width} gives the explicit width. Appendix~\ref{sec:cert}
explains how to check the computation. Appendix~\ref{sec:lean} lists
the corresponding Lean declarations.
\section{What the outside can see}\label{sec:tests}

Fix a cycle $C$ of length $k$ bounding a closed disc. Its labelled
vertices, in cyclic order, form the \emph{rim}. A \emph{filling} is
a graph drawn in the disc. An edge can ask its ends to be equal or
to be different. Repeated constraints count once, and contradictory
constraints give zero. The rim edges always ask for different colours.
Ordinary edges ask for different colours too. The \emph{order} of a
filling is the number of vertices strictly inside the disc, before
any equality constraints are contracted. The empty filling consists
of the rim alone. A subdisc includes everything on and inside a simple
cycle. We call a filling \emph{ordinary} when all its edges require
different colours. An \emph{ordinary disc} is a simple plane graph
with outer cycle $C$ and ordinary edges. It is triangulated if all
its inner faces are triangles. Its
\emph{area} is the number of those triangles.

Fix a proper colouring of the rim. At a positive integer $n$ large
enough to supply these colours, a filling counts extensions to its
interior using $n$ colours. We want to keep the information needed to
compute these counts, even when we later put $n=5$.

\subsection{A basis that survives specialization}

A partition of the rim is \emph{noncrossing} if two distinct blocks
never alternate around the rim. It is \emph{proper} if no block
contains consecutive positions, including the last and first. For
such a partition $p$, let $E_p$ require equality within each block.
Different blocks may have the same colour. The partition into
one-element blocks gives the constant $\one$.

Join successive elements of each block in linear order by equality
edges. These edges form a noncrossing forest. Its indicator is $E_p$.
The complementary indicator $\one-E_p$ is also a sum of fillings of
order zero. Order the forest edges and stop at the first equality
that fails, keeping the earlier equalities and putting an inequality
on that edge. For instance, if the only nonsingleton block consists
of three positions $a,b,c$, the two terms are $[a\ne b]$ and
$[a=b][b\ne c]$.

\begin{lemma}[Boundary expansion]\label{lem:basis}
For every filling $F$ there are unique polynomials $f_p\in\mathbb Z[x]$
such that, for every integer $n\ge1$ and every proper rim colouring $c$
with $n$ colours, the number of extensions is $\sum_p f_p(n)E_p(c)$.
We write $F(x)=\sum_p f_p(x) E_p$ in the \emph{boundary space}, the
real vector space with basis indexed by proper noncrossing partitions.
\end{lemma}
\begin{proof}
Expand each inequality away from the rim as one minus equality.
In each term an equality component missing the rim contributes $x$.
The other components induce a noncrossing partition by planarity.
If it violates a rim inequality discard the term. This computation
counts extensions whenever the prescribed rim colours are available.

For uniqueness, evaluate on colourings with equality partition
exactly $q$, one for each proper noncrossing $q$. The entry at $p$
is one precisely when $p$ refines $q$. The resulting matrix is
triangular with diagonal one in a linear extension of refinement
order. This works at arbitrarily large integers, hence determines
the polynomials.
\end{proof}

We specialize the \emph{coefficients} at five, keeping the entire
basis. A star seeing $s$ distinct rim colours has
extension polynomial $x-s$. On a pattern with six distinct colours
its formal value at five is $-1$. The six-colour pattern
cannot occur on a palette of five. Keeping the formal coordinates
lets us use the same triangular matrix as $x$ varies, and estimate
the change in each coefficient separately.

\begin{lemma}[Gluing]\label{lem:glue}
Fix a real parameter $x$ and an exterior $X$. There is a linear
map taking $F(x)$ to the value of $X\cup F$ for every filling $F$.
The target is $\mathbb R$ for a closed graph and the boundary space
of the outer rim if $X$ is an annulus. The exterior may identify
positions on the inner rim provided consecutive positions must differ.
\end{lemma}
\begin{proof}
Glue the exterior to the forest for each $E_p$ separately, contracting
equalities. A loop of inequality gives zero. Extend this prescription
linearly. At large integer palettes the result counts colourings by
first fixing the exterior and then extending over the disc.
The same argument works with prescribed colours on a further outer
rim. Lemma~\ref{lem:basis} and polynomial identity therefore give
the asserted map in both the open and closed cases. Repeated positions
simply restrict the exterior colourings in the same summation.
\end{proof}

\subsection{Deleting a vertex}

We use the following identity both on closed graphs and inside discs.
Let $v$ be a free vertex, meaning that all constraints at $v$ are
inequalities. In a disc take $v$ in the interior.
Order its distinct neighbours as $u_1,\ldots,u_b$.
Let $F_{ij}$ be $F-v$ with $u_j=u_i$ and $u_j\ne u_h$ for all $h<i$.
Then
\begin{equation}\label{eq:repeat}
 F(x)=(x-b)(F-v)(x)+\sum_{1\le i<j\le b} F_{ij}(x).
\end{equation}
Indeed, start by excluding one colour for each neighbour. Each repeated
colour restores one choice for every occurrence after its first.
For each such occurrence $j$ there is a unique first match $i$.
This proves the formula on large palettes, hence formally.
All added constraints draw in the vacated star. Slide its centre
along the spoke to $u_j$ and retain just the required edges.
The centre is gone, so the order has dropped by one.
We call \eqref{eq:repeat} the \emph{first-repetition identity}.

\section{Why a reserve suffices}\label{sec:continuity}

\begin{definition}\label{def:reserve}
For $m>0$ let $\K_m$ be the cone of nonnegative real combinations
of the vectors at five of all fillings of order less than $m$ on
the given rim. We call these fillings \emph{tests}. An ordinary
disc $F$ of order $m$ has a \emph{reserve} if
\[
                F(5)=b\one+\sum_i a_i T_i(5),
         \qquad b>0,\quad a_i\ge0,\quad T_i\text{ tests}.
\]
\end{definition}

Only the number of interior vertices has to decrease. We can add
chords, identify boundary vertices and change the entire triangulation
inside.

\begin{lemma}[Spending the reserve]\label{lem:spend}
If $F$ has a reserve, the same tests together with order-zero
fillings give a nonnegative replacement, with positive empty
coefficient, throughout some neighbourhood of five.
\end{lemma}
\begin{proof}
Keep $b$ and the $a_i$ fixed. Write
\[
 F(x)-b\one-\sum_i a_i T_i(x)=\sum_p e_p(x)E_p.
\]
Each $e_p$ vanishes at five. By continuity we can arrange
$\sum_p |e_p(x)|<b/2$. A positive coefficient already gives a
test. For a negative one use
\[
             -cE_p=c(\one-E_p)-c\one\qquad(c>0).
\]
The complements are sums of tests. We have spent at most half
the reserve.
\end{proof}

\begin{prop}[Finite unavoidability]\label{prop:finite}
Suppose every sufficiently large simple triangulation of the
sphere contains a disc from some fixed finite family of positive-order
discs with reserves. Then there is a common $\epsilon>0$ for which
the conclusion of the theorem holds.
\end{prop}
\begin{proof}
First consider $x>5$. By Euler's inequality there is a vertex of
degree at most five in any nonempty simple planar graph. In
\eqref{eq:repeat} the deletion has positive coefficient and all
other terms are smaller planar graphs after contraction, possibly
with a loop of inequality, which gives zero. Starting with the empty graph of value one, induction
gives strict positivity. At five we have the five-colour theorem.

For $x$ just below five, take a common closed interval ending at
five on which Lemma~\ref{lem:spend} works for every family member.
Shrink it if necessary to keep all small triangulations and graphs
on at most two vertices positive. There are only finitely many up
to isomorphism and each has positive value at five.

Fix $x$ in the interval. Among counterexamples choose one with the
fewest vertices and, subject to that, maximize
the number of edges. A missing drawable edge $e$ gives
$P_G=P_{G+e}+P_{(G+e)/e}$, a sum of two positive values by the
two choices. Thus the counterexample is maximal planar, hence a
large simple triangulation of the sphere.

Replace the guaranteed disc and glue back the exterior. Each
term is a smaller planar graph, contributing nonnegatively even
if contraction creates a loop. The empty filling simply deletes the interior
vertices and therefore contributes strictly positively.
This is a contradiction.
\end{proof}

\section{Finding a bounded replacement}\label{sec:separator}

What could force a finite family to be unavoidable? In a large
triangular grid the number of vertices in a round patch grows
quadratically with its perimeter. We will prove that a disc avoiding
replacements can grow only linearly. A separator lets us exploit the
discrepancy without assuming that the triangulation looks like a grid.

\begin{prop}[Linear area bound]\label{prop:area}
Let $A=320$. In a triangulated disc of perimeter $k$ with no
positive-order subdisc of perimeter at most $k$ having a reserve,
there are at most $A(k-3)$ interior vertices.
\end{prop}

We first deduce unavoidability. Sections~\ref{sec:critical}--\ref{sec:flat}
prove Proposition~\ref{prop:area}.
Write $a=2A+1$. If a triangulated disc has perimeter $k$ and interior
order $m$, its area $n$ satisfies $n=2m+k-2$. The proposition therefore
supplies a positive-order subdisc with a reserve whenever $n>ak$.
We cut down to a disc of bounded area while preserving this strict
inequality. We also keep $k\le 10.5\sqrt n$ so that capping the rim
requires few vertices and the separator stays short.

Set $N=(18a)^2$. Start with a sphere having more than $N$ triangular
faces and remove the interior of any one face. The resulting disc has
$n\ge N$ and $k=3$, so the two inequalities hold. Whenever $n>N$,
cap the disc by joining a new vertex to its rim. The capped
triangulation has $(n+k+4)/2$ vertices. Put weight $1/n$ on each
old triangular face and zero weight elsewhere. Miller's weighted
separator theorem for a $2$-connected plane triangulation on $v$
vertices gives a simple cycle of length at most $\sqrt{8v}$, with
at most two thirds of the weight on either side, provided every
face has weight at most two thirds \cite[Theorem~1]{Miller}.
Substituting $v=(n+k+4)/2$, we can therefore choose a simple
cycle of length at most $2\sqrt{n+k+4}+4$ with at most $(2n+1)/3$
old triangles on each side.\footnote{We allow this rounding because
Lean proves the separator bound directly, using breadth-first layers
with integer stride $\lfloor\sqrt{v/2}\rfloor+1$. Its length bound is
$4\lfloor\sqrt{v/2}\rfloor+4$.}

Put $r=\sqrt n$. Since $A=320$, we have $r\ge 18a=11538$ and
$k\le 10.5r$. The length $s$ of the cycle satisfies
\[
 s\le 2\sqrt{n+k+4}+4\le 2.004r+4\le 2.01r.
\]
For the middle inequality, $10.5r+4\le(1.002^2-1)r^2$ already
holds for $r\ge 11000$. If the cycle avoids the cap vertex, take
the side away from the cap. All the open cap triangles lie on the
side containing the new vertex, so the chosen disc consists entirely
of old triangles, even if its cycle visits the old rim several times.
Its area is at least $(n-1)/3\ge n/4$,
and its rim has length at most $s$. Thus the rim is shorter than
$10.5$ times the square root of the new area. Also
$a s\le 2.01ar<r^2/4$ since $r\ge18a$.

If the cycle passes through the cap vertex, delete the two
cycle edges at that vertex. Split the remaining path at each visit
to the old rim and discard edges already on the rim. At least one
path remains, since otherwise all old triangles would be on one
side. Add these paths to the rim. They have distinct endpoints on the rim
within each path and otherwise lie in its interior. Each splits
a region into two discs. Each old triangle belongs to one child
disc, and no child crosses the separator, so its area is at most
$(2n+1)/3$. In the sum of child perimeters every interior
separator edge costs twice, giving a total of at most
$k+2s\le14.52r$.

Let $w$ be a child's area divided by $n$. A perimeter below both
$10.5r\sqrt w$ and $18rw$ suffices for the two invariants, since
$18a\le r$. We therefore seek a lower bound on
$\min(18w,10.5\sqrt w)$ whose sum over the children is large. Take
\[
 g(w)=18w-10.3\max(0,w-1/3).
\]
For $0\le w\le1/3$, $g(w)=18w\le10.5\sqrt w$. For
$1/3\le w\le0.667$ it is the line of slope $7.7$ starting at
$(1/3,6)$. The line is below $10.5\sqrt w$ at both endpoints
and hence throughout, by concavity. Here $0.667$ includes the
rounding in $(2n+1)/(3n)$.

The child fractions sum to one. If just one fraction exceeds
$1/3$, its excess is at most $0.667-1/3<0.334$. If at least two
exceed $1/3$, their total excess is at most $1-2/3<0.334$.
Consequently the sum of their perimeter thresholds $rg(w)$ is
at least $r(18-10.3\cdot0.334)>14.52r$. At least one child has
perimeter below its threshold and satisfies both invariants.

The area strictly decreases, so the descent ends at a disc
with $n\le N$ and perimeter at most $K=10.5\sqrt N=189a$.
By Proposition~\ref{prop:area} this disc contains a positive-order
subdisc with a reserve and perimeter at most $k\le K$. Its area is
at most $N$.

Take as our family all simple triangulated discs of positive order
with a reserve, area at most $N$ and rim length at most $K$.
The area and perimeter bounds give a bound on the number of vertices,
so this family is finite up to isomorphism.

\section{Turning failure into a linear inequality}\label{sec:critical}

From here through Section~\ref{sec:flat} we evaluate boundary vectors at five. We want to
understand a disc that has no reserve. The advantage of using
\emph{all} smaller tests is that a separating hyperplane then tells
us the sign of every local modification that reduces order.

\begin{definition}\label{def:critical}
An ordinary disc $G$ of order $m>0$ is \emph{critical} if there
is a linear functional $\ell$ on the boundary space such that
\[
 \ell(\one)=1,\qquad \ell(\K_m)\ge0,\qquad \ell(G)=0,
 \qquad \ell(H)>0
\]
for every proper subgraph $H$ of $G$ retaining the entire rim.
We call $\ell$ a witness. At order zero we regard the empty
filling as having a reserve and any nonempty set of chords as
critical.
\end{definition}

\begin{lemma}[Extraction]\label{lem:extract}
A disc without a reserve contains a critical subgraph on the same rim.
\end{lemma}
\begin{proof}
A chord alone will do if there is one. Otherwise choose an
inclusion-minimal failure $G$. Write $m$ for its order, which
must be positive. The cone $\K_m$ is polyhedral. Indeed, after
labelling the fewer than $m$ interior vertices there are finitely
many possible lists of constraints up to repetitions. Contradictory
constraints give zero. The empty filling $\one$ lies
in the interior of this cone, since $E_p$ and $\one-E_p$ belong
to it for every $p$. In particular $\one\pm E_p$ both belong to
it. Having a reserve is therefore equivalent to being interior.
One direction uses that adding a cone element preserves the
interior. For the other subtract a sufficiently small multiple of
$\one$.

Separation gives a nonzero functional nonnegative on $\K_m$ and
nonpositive on $G$. It is positive on the interior, so normalize
it on $\one$. If its value on $G$ is negative, interpolate with
evaluation at the rim colours of an actual five-colouring of $G$.
This evaluation is nonnegative on all tests, one on $\one$ and
positive on $G$. Thus we can arrange $\ell(G)=0$.
Every proper subgraph retaining the rim has a reserve at its own
order by minimality, or is empty. Its value is strictly positive.
\end{proof}

\begin{lemma}[Inheritance]\label{lem:inherit}
Every nonempty subdisc of a critical disc is critical.
\end{lemma}
\begin{proof}
For positive interior order $r$, glue the actual exterior of the
subdisc to its boundary vectors and apply $\ell$. The exterior
uses $m-r$ vertices off the original rim, so a test of order less
than $r$ gives a test of order less than $m$. The empty filling
on the new rim gives a proper subgraph globally. Divide by its
positive value. The whole subdisc has value zero and its proper
rim-preserving subgraphs give proper subgraphs globally. For
order zero use the chord convention.
\end{proof}

A positive-order critical disc is 2-connected. A component disjoint
from the rim factors out as a strictly positive number by the
five-colour theorem. A piece attached at just one vertex does too,
since fixing the colour there gives the same number of extensions
for each of the five choices. These factorizations hold formally by
colour symmetry on large palettes and polynomial continuation
(for a single attachment the factor is $P(x)/x$). Removing the
piece would leave a proper subgraph of value zero.

Every interior vertex has degree at least five. Otherwise
\eqref{eq:repeat} gives a strictly positive deletion term and
nonnegative remaining terms. At degree five the deletion
coefficient is zero, so \emph{every} term in the sum is zero.
Putting any two neighbours first gives the following useful rule.
\begin{quote}
Delete an interior vertex of degree five and identify any two of its
neighbours. The resulting test has value zero.
\end{quote}
Another consequence will be used after a reduction. If a test of
value zero has a free interior vertex of degree at most four, deleting
that vertex still gives value zero, by the positive deletion coefficient.

\section{An area budget for a critical disc}

Hereafter a face of a disc means an inner face. Let $k,m$ be the
rim length and interior order. For a connected disc define
\[
 d=|E|-k-3m,\qquad
 u=\#\{f:|f|\ge4\},\qquad D=d+0.8u .
\]
We count all edges, including the rim, and measure a face by the
length of its boundary walk. All decimals are exact rationals.
Euler's formula gives
\begin{equation}\label{eq:potential}
 D=k-3-\sum_f w(|f|),\qquad
 w(3)=0,\quad w(j)=j-3.8\quad(j\ge4).
\end{equation}
A triangulation has $d=k-3$. Each missing diagonal costs a unit
of $d$. We give back $0.8$ on each long face to help pay for the
degree count. This leaves a positive cost even for a quadrilateral.

Call a 2-connected subgraph $J$ containing the rim a skeleton.
If it cuts $G$ into
fillings $F$, then
\begin{equation}\label{eq:add}
                 D(G)=d(J)+\sum_F D(F).
\end{equation}
Every extra edge and every extra interior vertex is counted in one
filling. An empty filling still contributes $0.8$ if its rim is long.

\begin{lemma}[Critical area bound]\label{lem:critical}
Every critical disc of order $m\ge2$ satisfies
\[
               D\ge 2.83+\rho m,\qquad \rho=1/320.
\]
For $m=1$ we have $d\ge2$. For $m=0$ we have $d\ge1$, since
$d$ counts chords and a critical disc of order zero has at least one.
\end{lemma}

The singleton bound follows from minimum degree. The intercept
$2.83$ leaves $0.03$ beyond the two units needed for a singleton
and the $0.8$ refund on a long face. We shall spend that margin
when we undo an identification.

\begin{proof}[Proof of Proposition~\ref{prop:area} assuming Lemma~\ref{lem:critical}]
We prove the stronger bound $m\le A w(k)$ by induction on the
number of triangles. Order zero is immediate. Otherwise extract
a critical subgraph on the same rim, taking just one chord if
available. Write $h$ for its order. By \eqref{eq:potential} and
the three cases of the lemma,
\[
                     h/A+\sum_f w(|f|)\le w(k).
\]
Indeed a triangular rim cannot support a nonempty critical disc,
and for $k\ge4$ we need $D\ge0.8+h/A$. Each face has smaller
perimeter than $k$. This is clear for a chord, and for positive
order the sum of face weights is at most $k-5$, whereas a face
of length at least $k$ costs at least $k-3.8$. Each face also
contains fewer triangles than the original disc. Induction therefore
applies inside every face with the required perimeter restriction.
Adding the bounds gives $m\le h+A\sum_f w(|f|)\le A w(k)$.
\end{proof}

\subsection{Standing assumptions for the proof of the critical area bound}

\begin{proof}[Proof of Lemma~\ref{lem:critical}]
Let $G$ be a counterexample
to Lemma~\ref{lem:critical} with as few edges as possible, over all
rims and witnesses. Fix its witness $\ell$. We have $m\ge2$.
The key point is that induction is available both for proper
subdiscs by Lemma~\ref{lem:inherit} and for critical graphs obtained
by identification, which need not occur as subgraphs.

Every triangle or quadrilateral other than the rim encloses no
vertex. Otherwise its subdisc would satisfy $D\ge2$ by induction
but $D\le1$ by \eqref{eq:potential}. In particular each such
triangle is facial. Also $G$ has no chord. A chord splits it
into two discs, with $D(G)=1+D_1+D_2$ by \eqref{eq:add}.
If only one side has positive order its order is at least two.
If both do, each contributes at least $2+\rho(m_i-1)$.
Either way we get the desired inequality.

Every interior vertex has an interior neighbour. Otherwise all the
edges at some interior vertex would run to the rim, dividing $G$
into at least five sectors. This skeleton contributes at least two to $d$.
There is at least one sector of positive order, and each such
sector contributes at least $2+\rho(m_i-1)$ to \eqref{eq:add}.
Summing over them again proves the bound.

\section{What can surround a vertex of degree five?}

In the rest of the area argument a \emph{five}, \emph{six} or
\emph{seven} means an interior vertex of that degree in $G$. A
\emph{contact} is an edge from an interior vertex to the rim.
We first use the zero-value rule locally, then use it to make a
smaller critical disc.

\begin{lemma}\label{lem:four}
In the minimal counterexample $G$, no four fives form a cycle, even if the cycle has a chord.
\end{lemma}
\begin{proof}
Four interior vertices cannot form a complete graph, since some
triangle would enclose a vertex. Number the cycle so that 1 and 3
are nonadjacent. The possible edge $02$ can stay.

Delete the four vertices, leaving $F$.
Write $B_i$ for the neighbours of $i$ outside the four.
Let $T(B)$ add to $F$ one vertex joined to the set $B$ of
attachments. Let $I(p,B)$ require an attachment $p$ to differ
from all members of $B$. These tests draw by shrinking a spanning
tree of the cycle to a star and, for $I$, contracting the spoke
to $p$. They use at most one new vertex.

Delete 0 and identify 1 and 3. The result has value zero. Vertex
2 has lost a distinct neighbour, so deleting it preserves zero.
We have obtained
\[
                       \ell(T(B_1\cup B_3))=0.
\]
On the other hand, for $p\in B_1$ delete 1 and identify $p$ with
0. Now delete 2 and then 3. Each has degree at most four when
deleted, since its predecessor is gone and merging two other
vertices cannot increase its degree. The result gives
$\ell(I(p,B_0))=0$. An inequality loop gives zero directly.
Interchanging 1 and 3 gives the same result for $p\in B_3$.

Now $T(B_0)$ is just $G$ with vertices $1,2,3$ deleted. Thus
$\ell(T(B_0))>0$ by criticality.
Adjoining a spoke to a new $p\in B_1\cup B_3$ preserves this value,
since for $B\supseteq B_0$
\[
                  T(B)-T(B\cup\{p\})=I(p,B)
\]
as boundary vectors. To see that the right side still has
value zero, refine $I(p,B_0)$ by further inequalities one at a
time. Each refinement and its complementary equality are
admissible on the contracted star and hence nonnegative. Removing
any unwanted spokes can only increase the value by the same
identity. This contradicts $\ell(T(B_1\cup B_3))=0$.
\end{proof}

\subsection{Splitting an identification}

Suppose two consecutive triangles meet along an edge from a five $v$
to a vertex $x$. The other two corners, $a$ and $b$, may be
identified after deleting $v$. The gain is that we can apply
induction to a smaller obstruction. The cost is that we have to
recover the vertices and edges lost in making it. The next lemma
describes two situations where we can afford this cost.

\begin{lemma}[Splitting]\label{lem:split}
In $G$, let $v$ be an interior five with neighbours in cyclic order
\[
                        a,x,b,y,z .
\]
Assume $a,x,b$ are interior and $ax$,$xb$ are edges bounding triangles
with $v$. Suppose at most one of $y$,$z$ lies on $C$. Then

\begin{enumerate}
\item $x$ cannot have degree six.
\item If either $y$ or $z$ is an interior five, $x$ must be a five,
   $a$ and $b$ both have rim contacts and together have at least five
   rim contacts. In this case $x$ has exactly two rim contacts and
   its other neighbours are $a,v,b$.

\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Identify the two flanks.}
The vertices $a$ and $b$ are nonadjacent since otherwise a triangle through $v$
would separate its neighbours. Their only common neighbours are
$v$ and $x$. For any other common neighbour $q$, the four-cycle
$a,v,b,q$ encloses $x$ or at least one of $y,z$, by the order at $v$.
When $a$ and $b$ have the same colour, the edge $ax$ already enforces the condition
at $bx$. Delete $v$ and $bx$, then identify $a,b$ along the freed
path to form a vertex $\bar u$. The resulting plane graph $M$ has
value zero by first repetition.
The test imposing $a=b$ has order $m-1$. After contraction $M$
itself has $m-2$ interior vertices, so every subgraph of $M$
retaining $C$ also has nonnegative value.

\textbf{Find the smaller obstruction.}
Choose an inclusion-minimal subgraph $H$ retaining the rim with
value zero. It contains the merged
vertex $\bar u$ and has an edge only $a$ can supply and one only $b$ can
supply. Otherwise $H$ already occurs in $G-v$, with $a$ or $b$
in the role of $\bar u$ if needed. Such a proper subgraph retaining
the rim has strictly positive value. The value depends only on the rim-labelled
graph by the boundary expansion. In particular $H$
has positive order $h$, is critical with the same witness $\ell$
and is therefore 2-connected.

\textbf{Restore the path.}
Restore $\bar u$ to the path $a,v,b$ using the original edges. The two
sets of incident edges are consecutive around $\bar u$ by the path contraction.
The resulting skeleton $J$ in $G$ is 2-connected. Deleting $v$ leaves the
two ends connected via $H-\bar u$, and deleting either end leaves the other
attached to $H-\bar u$. Deleting any other vertex preserves connectivity by
contraction of the intact path. Both blocks of edges at $\bar u$
are nonempty, so there are two transitions between them. They
belong to different faces of $H$ since 2-connectedness makes the
face boundaries simple. These
faces each gain two in perimeter. All other face lengths are unchanged.
Call the enlarged faces the $x$ side and the $yz$ side according to the
remaining edges of $v$ inside them.

\begin{center}
\begin{tikzpicture}[scale=.85,every node/.style={font=\small},thick]
\begin{scope}[xshift=-3.6cm]
\draw[ink] (-2,1.4)--(0,0)--(2,1.4) (-2,-1.4)--(0,0)--(2,-1.4);
\draw[ink,dashed] (-2,1.4) to[bend left=23] (2,1.4) (-2,-1.4) to[bend right=23] (2,-1.4);
\fill (0,0) circle(2pt) node[right=2pt] {$\bar u$};
\node at (0,1.15) {$j_1$}; \node at (0,-1.15) {$j_2$};
\end{scope}
\draw[->,rust] (-1.0,0)--(1.0,0);
\begin{scope}[xshift=3.6cm]
\draw[ink] (-2,1.4)--(-1,0)--(-2,-1.4) (2,1.4)--(1,0)--(2,-1.4);
\draw[ink,dashed] (-2,1.4) to[bend left=23] (2,1.4) (-2,-1.4) to[bend right=23] (2,-1.4);
\draw[very thick,rust] (-1,0)--(1,0);
\fill (-1,0) circle(2pt) node[left] {$a$} (1,0) circle(2pt) node[right] {$b$} (0,0) circle(2pt) node[above right] {$v$};
\draw[gray,thin,->] (0,0)--(0,.62) node[right,ink] {$x$};
\draw[gray,thin,->] (0,0)--(.58,-.57) node[right,ink] {$y$};
\draw[gray,thin,->] (0,0)--(-.58,-.57) node[left,ink] {$z$};
\node at (0,1.24) {$j_1+2$}; \node at (0,-1.24) {$j_2+2$};
\end{scope}
\end{tikzpicture}\\
\small The transition faces have lengths $j_1,j_2$ before the split and gain two edges each. Additional incidences at $\bar u$ are suppressed. The arrows show where the edges from $v$ to $x,y,z$ enter the two faces.
\end{center}

\textbf{Account for the two enlarged faces.}
For each face of $J$ let $F$ be its actual filling in $G$, including its
boundary, $t$ its interior order and $j$ its corresponding old length in $H$.
Let $B_F=D(F)-0.8[ j\ge4 ]$. Empty fillings have $d$ zero but still
count the face itself in the long-face count. Equation~\eqref{eq:add} gives
\[
         D(G)=D(H)-4+\sum_F B_F,\qquad m=h+2+\sum_F t .          \tag{S}\label{eq:split}
\]
Indeed restoring the path adds two vertices and two edges. All
nonempty fillings are proper subdiscs. On unchanged faces
$B_F\ge\rho t$, by induction or the chord count.

Each enlarged face contributes at least $2+\rho t-\rho$.
Moreover it contributes at least $2+0.03+\rho t$ if $t\ge2$ or
if $t=1$ and $d(F)\ge3$. For positive $t$ this follows immediately
from induction except when $t=1,d(F)=2$. Then there are just five
spokes and no chord, so $\#\{\text{long faces of }F\}\ge1$ if the enlarged length is at
least six. Thus any old discount is paid back. For $t=0$ there are at
least two chords. On the $yz$ side these are $vy$,$vz$. On the $x$ side
there is $vx$ and at least one of $ax$,$xb$ missing from $J$, since only
one representative of $ux$ can be used. That missing edge lies on
the $x$ side by the two facial triangles at $vx$. With exactly two
chords a polygon of length at least six still has a nontriangular
face. Three chords already suffice.

\textbf{If the smaller obstruction has at least two interior vertices.}
For $h\ge2$ apply Lemma~\ref{lem:critical} to $H$, which has fewer edges than $G$.
Even one of the two stronger contributions in (S) yields
\[
 D(G)\ge 2.83+\rho h-4+4+0.03-\rho+\rho\sum_F t
       =2.83+\rho m+0.03-3\rho,
\]
contradicting the choice of $G$. If $x$ has degree six it is
absent from $H$, having lost $v$ and one further incidence in $M$. It is
inside the $x$ side, which then gives the stronger contribution, since
a singleton $x$ has degree six. If either $y$ or $z$ is an interior five it
is absent from $H$ after losing $v$. The $yz$ side gives the stronger
contribution, since in the singleton case there is also a chord
from $v$ to the other neighbour.

\textbf{The exceptional case.}
If $h=1$, all vertices of $H$ other than $\bar u$ are on $C$.
Cancel the old face discounts in \eqref{eq:split} to obtain
\[
               D(G)=d(H)-4+\sum_F D(F),\qquad d(H)\ge2.
\]
On unchanged faces $D(F)\ge\rho t$. The $yz$ side contains at
least one interior vertex, since at most one of $y,z$ lies on $C$.
For $t\ge2$ induction gives $D(F)\ge2.83+\rho t$. For $t=1$
the edge from $v$ to the other neighbour is a chord, so $D(F)\ge3$.

The $x$ side contains $x$. If it too satisfies $D(F)\ge2.83+\rho t$,
then $D(G)\ge2-4+2(2.83)+\rho(m-3)>2.83+\rho m$.
Thus $t=1$ and $d(F)=2$ on this side. The five spokes at $x$
go to $a,v,b$ and two vertices on $C$. All the edges at $\bar u$
in $H$ lead to $C$. There are at least five of them and each end of
the restored path supplies at least one. This proves both restrictions.
\end{proof}
\section{Paying for the vertices of degree five}

Euler's formula makes every vertex of degree five cost one unit
of degree deficit. Near the rim we can offset this by a contact.
The real difficulty is a five with no contacts. We shall show that
the gaps in its triangles and the high degrees of its neighbours
pay for it with a little left over.

\subsection{The available budget}

Let $P$ be the graph induced by the interior vertices. Write $c$
for its number of components and $l$ for the total length of their
outer walks. Recall that none of the components is an isolated
vertex. Each meets the rim by an edge, so none lies inside a
bounded face of another. An interior vertex with a contact is
\emph{exposed}, and otherwise is \emph{deep}. Every exposed vertex
occurs on an outer walk. Set
\[
 \lambda=l-\#\{\text{exposed vertices}\},\qquad
 \delta=\sum_{f\text{ bounded in }P}(|f|-3).
\]
In particular $\lambda$ counts all deep outer visits and all but
one visit per exposed vertex. Bounded faces of $P$ are faces of
$G$, since the rim is outside them.

Degrees will always mean degrees in $G$. Call a vertex of degree
at least seven \emph{high}. Let $H$ count exposed vertices of
degree at least six and put $S=\sum_{v\in P}(\deg_G v-6)_+$,
where $a_+=\max(a,0)$. Write $F_i$ for the number of fives with
exactly $i$ contacts. Our budget is
\[
             X=\lambda+\delta+H+S+0.8u.
\]
The reason for this choice is the exact identity
\begin{equation}\label{eq:budget}
                 D=3c+X-F_0.
\end{equation}
Indeed $|E(P)|=3m-3c-l-\delta$ by Euler. Since $G$ has no chord,
the number $t$ of contacts satisfies
\[
 d=t-3c-l-\delta,\qquad 2d=t+S-\sum_i F_i .
\]
Eliminating $t$ and using $l=\lambda+H+\sum_{i\ge1} F_i$ proves
\eqref{eq:budget}.

\subsection{What each deep five can collect}

Look at the five sectors between consecutive edges at a deep five
$v$. Call a sector a \emph{gap} if it belongs to the outer walk
or a bounded nontriangular face of $P$. A neighbour is \emph{complete}
if both sectors flanking its edge to $v$ are triangular faces of $P$.
By Lemma~\ref{lem:split}, a complete neighbour cannot be a six.
Moreover, if either neighbour two positions away is a five, the
complete neighbour is itself a five and its two flanks are exposed.

We measure the budget in hundredths, so that a deep five costs 100.
We will collect at least 106 for each. The numbers 56 and 25 below
come from a pentagonal face, whose budget is $100(2+0.8)=280$,
and a seven that can pay four times out of 100.
With no gaps, a five among the neighbours forces all the others
to be fives by going around the cycle in steps of two. But $v$
and three consecutive such neighbours would contradict
Lemma~\ref{lem:four}. So all five neighbours are high.

With one gap, number the neighbours $0,1,2,3,4$ cyclically with
the gap between 0 and 1. Positions 2, 3 and 4 are complete.
In the ordinary case neither 2 nor 4 is a five. Both are high and pay 25 each.
Neither 0 nor 1 can then be a five, since that would force 2 or
4 to be one. Only 3 can be a five.

In the exceptional case, either 2 or 4 is a five and hence both
are. Their common flank 3 is exposed. It cannot be a five, by
the four-cycle through $v,2,3,4$, so it is high and pays 50.
Both 2 and 4 have exactly two contacts and their two flanks are
exposed. Thus $v$ is the unique deep neighbour of each.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Sectors at $v$ & Payments collected & Total\\
\midrule
At least two gaps & 56 per gap & at least 112\\
No gaps & 25 from each neighbour & 125\\
One gap, ordinary & 56 and 25 from each of two high vertices & 106\\
One gap, exceptional & 56 and 50 from one high vertex & 106\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Checking that nobody overspends}

We keep track of some unused budget, because we will need to
count the vertices near the boundary and the long faces. Let $I$
count, with multiplicity, corners of bounded nontriangular faces
of $P$ that are \emph{not} at deep fives. Set $J=(I-u)_+$.

\textbf{Gaps.} Outer gaps cost at most $56\lambda$, saving
$44\lambda$. A bounded face of length $j\ge4$ has
$100(j-3+0.8)$ available from $\delta+0.8u$. For $j\ge5$
this pays 56 per corner, saving 56 for every unused corner.
A bounded quadrilateral has a simple boundary, since its walk
contains a cycle and the graph is simple. It has at most three
five corners by Lemma~\ref{lem:four}. Its budget of 180 pays
for three, leaving at least 56 per unused corner beyond the
first. There are at most $u$ quadrilaterals, so the total saving
on bounded faces is at least $56J$.

\textbf{Deep high vertices.} At a deep seven all payments are
ordinary single payments of 25. Each recipient has at most one
five neighbour, and the paying edge lies in triangles on both
sides. Three consecutive recipients in the cyclic order are
impossible, since the middle one would see both others. Thus at
most four of seven positions pay (each three consecutive positions
contain at most two). At degree $j\ge8$ use $25j\le100(j-6)$.

\textbf{Exposed vertices.} An exposed six saves its entire allocation.
At a high vertex
charge a single payment to the recipient's position in the cyclic
order. Charge a double payment to the two positions flanking the
recipient instead. These are exposed fives whose unique deep
neighbour is the recipient, so neither can be used twice or
be a recipient itself. At least one position leads to the rim.
The cost at degree $j\ge7$ is therefore at most
$25(j-1)\le100(j-6)+50$. This saves 50 for each of the $H$
vertices, including the sixes.

Adding gives $106 F_0\le100 X-44\lambda-50H-56J$.
What remains after paying for the deep fives is
$Y=X-F_0=D-3c$. In particular
\begin{equation}\label{eq:saving}
             6X+44\lambda+50H+56J\le106Y.
\end{equation}

\section{From the boundary to the flat patch}\label{sec:flat}

\subsection{Counting single contacts}

A five with several contacts is easy to count. Each contact after
its first contributes to the surplus in the formula for $2d$.
More precisely, set $Q=\sum_{i\ge2}F_i$ and
$T=\sum_{i\ge3}(i-2)F_i$. Since each exposed nonfive contributes
at least one contact,
\begin{equation}\label{eq:contacts}
          Q+T\le 2D+F_0-S-H-1.6u .
\end{equation}
To count the remaining $F_1$ fives we use splitting a second time.

Consider a five $v$ with one contact, off the bounded nontriangular faces,
with just one outer visit. Write its neighbours in cyclic order
as the rim vertex followed by $1,2,3,4$. The outer visit is at
the sector containing the rim vertex. Thus 1 and 4 are the
adjacent visits and all three intervening sectors are triangular.
If 1 and 4 are both exposed fives, apply Lemma~\ref{lem:split}
at position 2 with opposite five 4, and at position 3 with
opposite five 1. Positions 2 and 3 each have exactly two
contacts. The flank sums for $(1,3)$ and $(2,4)$ are at least
five each, so 1 and 4 each have at least three contacts.

Charge $v$ to its successor visit in this case. A visit has only
one predecessor, so a first visit at each such high-contact five
is paid for by $T$. Otherwise charge to an adjacent visit at a
deep vertex or a nonfive, at most twice per visit. The primary
visits at exposed nonfives cost at most $2H$. A single-contact
five with multiple visits can charge one of its own extra visits.
The extra visits at these three types of vertices are disjoint
and cost at most $2\lambda$ altogether, counting every deep visit
as extra. This bounds the single-contact fives off bounded long
faces by $T+2H+2\lambda$.

\subsection{Marking all defects}

Mark all fives, high vertices, exposed vertices, vertices on outer
walks, and vertices on bounded nontriangular faces of $P$. Write $U$
for their number. Count deep fives, multiple-contact fives and
the single-contact fives just bounded. Add exposed nonfives,
high vertices and deep outer visits. Every remaining mark is
covered by $I$, including any single-contact five previously
set aside. Using \eqref{eq:contacts} and then \eqref{eq:saving},
\begin{align*}
 U&\le F_0+Q+T+2H+2\lambda+H+S+\lambda+I\\
  &\le 2D+2F_0+2H+3\lambda+J\\
  &=6c+2X+2H+3\lambda+J
    \le 6c+\tfrac{106}{3}Y.
\end{align*}

\subsection{The only computation}

Every unmarked vertex has degree six and is surrounded by six
triangular faces of $P$. To bound the remaining area we need
only the following local fact. This patch is configuration
\href{https://github.com/near-linear-4ct/reducible-configurations/blob/main/D/D2834.conf}{D2834}
in the catalogue of Inoue et al.~\cite{Inoue}. Its boundary is
the cycle of \emph{outside} neighbours of a ten-vertex patch.

\begin{prop}[Flat replacement]\label{prop:flat}
In the triangular lattice take two adjacent vertices and all
their neighbours. The filling on these ten vertices, with all
their incident edges and the surrounding fourteen-position rim,
has a reserve at five using tests of order at most one.
\end{prop}

\begin{center}
\begin{tikzpicture}[x=1.04cm,y=1.04cm]
\foreach \i/\x/\y in {0/-1.5/0,1/-1/.866,2/0/.866,3/1/.866,4/1.5/0,5/1/-.866,6/0/-.866,7/-1/-.866}{
 \coordinate (v\i) at (\x,\y);
}
\coordinate (a) at (-.5,0);\coordinate (b) at (.5,0);
\foreach \i/\x/\y in {0/-2/-1,1/-2.5/0,2/-2/1,3/-1.5/2,4/-.5/2,5/.5/2,6/1.5/2,7/2/1,8/2.5/0,9/2/-1,10/1.5/-2,11/.5/-2,12/-.5/-2,13/-1.5/-2}{
 \coordinate (p\i) at (\x,.866*\y);
}
\draw[ink,thick] (a)--(b);
\foreach \i in {6,7,0,1,2}\draw[ink,thick] (a)--(v\i);
\foreach \i in {2,3,4,5,6}\draw[ink,thick] (b)--(v\i);
\draw[ink,thick] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--cycle;
\foreach \i/\j/\k in {0/0/2,1/2/4,2/4/5,3/5/7,4/7/9,5/9/11,6/11/12,7/12/14}{
 \foreach \t in {\j,...,\k}{
  \pgfmathtruncatemacro{\z}{mod(\t,14)}
  \draw[gray] (v\i)--(p\z);
 }
}
\draw[rust] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8)--(p9)--(p10)--(p11)--(p12)--(p13)--cycle;
\foreach \i in {0,...,13}\node[fill=white,text=rust,inner sep=1pt,font=\scriptsize] at (p\i) {\i};
\foreach \i in {0,...,7}\node[circle,fill=ink,text=white,inner sep=1.3pt,font=\scriptsize] at (v\i) {\i};
\foreach \i in {a,b}\fill[ink] (\i) circle (2.6pt);
\end{tikzpicture}

{\small The double wheel. The eight numbered vertices and the two centres
are deleted. The fourteen outer positions stay.}
\end{center}

Appendix~\ref{sec:cert} proves Proposition~\ref{prop:flat} by an exact identity.
To apply it we use both the six-valency of unmarked vertices and
the short-cycle exclusions in our minimal counterexample.
Suppose two adjacent unmarked vertices
have no marked neighbours. Their links are induced six-cycles, since
any extra edge would give a nonfacial triangle. They share exactly
the two triangle tips. An extra edge joining exclusive neighbours
on opposite links would give a chordless four-cycle through the
chosen edge. Such a cycle has no interior vertices and would be
a face, impossible at an unmarked vertex. Thus their closed
neighbourhoods induce exactly the double wheel.

The outgoing edges occur in the order shown. Indeed at a common
tip two of the six edges go out and at each other vertex of the
eight-cycle three go out. Consecutive vertices of the cycle share
the terminal of their exterior triangle. This terminal lies outside
the wheel, since the only common neighbour of the pair in the
induced wheel is the centre of their interior triangle. Consecutive terminals
in each group are adjacent because the intervening sector is
triangular. Cut out a thin disc around the wheel with its internal
triangles. Each exterior position can be reached along the original
outgoing edges, even if two nonconsecutive positions lead to the
same vertex. Equivalently, route each position out along a separate
equality edge and contract it. All consecutive inequalities are
already present. Lemma~\ref{lem:glue} thus applies to the fourteen
positions without requiring fourteen distinct vertices.

The witness is strictly positive on the deletion, and nonnegative
on every replacement since at most one vertex is put back for ten.
Proposition~\ref{prop:flat} contradicts its vanishing on $G$.

\subsection{Finishing the area bound}

Let $U_1$ be the unmarked vertices adjacent to a mark and $U_2$
the other unmarked vertices. The preceding argument says precisely
that $U_2$ is independent. At a vertex of $U_1$ choose a marked
neighbour. Neither it nor its two flanks in the triangular link
can be in $U_2$. Of the remaining three consecutive neighbours
at most two can be in $U_2$. Counting edges between the two sets
gives $6|U_2|\le2|U_1|$.

Since all fives are marked, the sum of degrees of marks is at most
$6U+S-F_0\le6U+Y$. This bounds $|U_1|$. Consequently
\[
 m\le U+\tfrac43|U_1|\le9U+\tfrac43Y
   \le54c+\tfrac{958}{3}Y\le320(D-2.83).
\]
For the last step use $D=3c+Y$, $c\ge1$ and $Y\ge0$.
This contradicts our choice of $G$, proving
Lemma~\ref{lem:critical}.
\end{proof}

Propositions~\ref{prop:area} and
\ref{prop:finite} now give a uniform interval.

\section{How much of an interval?}\label{sec:width}

Write each boundary vector as a column with one entry per proper
noncrossing partition. To make the continuity argument quantitative,
we need to bound the number of entries and the change in a column
as we move away from five. The bounds must hold for every test.

\subsection{Three symbols per boundary position}

Put the $k$ positions in linear order. In each block draw an arc
$(i,j)$ between successive members. Shorten it to $(i,j-1)$.
Since adjacent positions have different colours, no arc collapses.
The shortened arcs form a noncrossing partial matching on $k-1$
positions. Indeed, a new collision would require an arc starting
at $j-1$ and ending beyond $j$, crossing the original arc.
Shortening preserves nesting and separates arcs that shared an
endpoint. Thus each position is unused, opens an arc or closes
one. A stack recovers the matching and lengthening recovers
the partition.

The first position cannot close and the last cannot open. Since
$3\le k\le K$, the dimension is bounded by
\[
               q=4z,\qquad z=3^{K-3}.
\]
It will be convenient to state the final estimate with the full
ternary count $R=9z=3^{K-1}$. The saving at the endpoints lets
us use especially simple bounds for the columns.

\subsection{Two uniform estimates}

Put $L=N+3$. A patch with at most $N$ triangular faces has at
most $L$ vertices including its rim, since the first triangle
has three vertices and each subsequent triangle in a connected
traversal adds at most one. Its tests have fewer vertices. A
triangulated sphere with at most $N$ faces satisfies the same
bound by Euler. After removing duplicate constraints and discarding
contradictions we have at most $3L$ edges.

Write $\|\cdot\|_1$ for the sum of absolute coefficients in the
equality basis. For a filling $F$ in this size range and
$0\le t\le1$,
\begin{equation}\label{eq:norms}
 \|F(5)\|_1\le 40^L,\qquad
 \|F(5)-F(5-t)\|_1\le t\,64^L .
\end{equation}
Indeed the edge expansion has at most $2^{3L}$ terms, each a
signed monomial of degree at most $L$ times an indicator. At five
its magnitude is at most $5^L$. For the change use
$5^j-(5-t)^j\le t6^j$, proved by induction from
$5^{j+1}-(5-t)^{j+1}=5(5^j-(5-t)^j)+t(5-t)^j$.
This gives $2^{3L}6^L\le64^L$. For a closed graph the same
argument bounds the absolute change in its chromatic polynomial.

\subsection{Keep the common denominator}

Take a reserve identity and combine repeated columns, keeping
the empty filling as representative for its column. We can assume
the columns with positive weight are independent. Given a dependence,
move the weights along it in a direction that does not decrease the
empty weight. If that weight stays fixed, choose the sign to
decrease some other weight. If it increases, another must decrease,
since an actual proper five-colouring of the rim evaluates the empty
column to one and all others nonnegatively. Move until a weight first
vanishes and repeat.

For $r\le q$ independent columns, restrict to $r$ coordinates giving
an invertible minor and clear its determinant by Cramer's rule:
\[
              aF(5)=b\one+\sum_{i=1}^{r-1} b_iT_i(5),
          \qquad a,b,b_i\in\mathbb Z_{>0}.
\]
Here $a$ and each $b_i$ are absolute determinants containing the
unit empty column. A determinant is bounded by the product of
the column one-norms by expansion over permutations. Thus
$a,b_i\le (40^L)^{r-1}$.
The empty column is constant and its coefficient is at least one.

At $5-t$ the error in the cleared identity consequently has
one-norm at most
\[
             t q\,64^L(40^L)^{q-1}.
\]
To see explicitly why equality at the endpoint is allowed, glue in
the exterior and let $S>0$ be its value with the empty filling.
As in Lemma~\ref{lem:spend}, each forest indicator has value between
$0$ and $S$, since both the forest and its complement have nonnegative
value by induction. Thus an error of one-norm at most $1/2$ costs
at most $S/2$. The empty coefficient is a positive integer, so we
retain at least $S/2>0$ in the cleared identity. The same error
bound keeps every small triangulation positive since its value at
five is an integer at least one.

\subsection{Substitution and rounding}

We have proved that the width $1/(2q\,64^L(40^L)^{q-1})$ suffices.
Use $64\le40^2$ and
\[
 (q+1)L=(4z+1)(N+3)\le (N/2)\,9z
\]
since $z\ge10$ and $N\ge100$. This gives the sufficient denominator
$2q\,40^{NR/2}$. We enlarge the prefactor from $2q$ to $5(N+4)R$
to give the same formula as the formal theorem, using $2q=8z<R$.
Thus, with $N=(18\cdot641)^2=133125444$
and $K=189\cdot641=121149$, we can in particular take
\[
 \epsilon_*=\frac{1}{5(N+4)R\,40^{NR/2}}
   =\frac{1}{665627240\cdot3^{121148}\cdot40^{66562722\cdot3^{121148}}}.
\]
To compare with the first page, $3^{121148}<10^{60574}$
because $3^2<10$. As $40<10^2$, the base-ten logarithm of the
denominator is less than
$9+60574+10^9\cdot10^{60574}<10^{100000}$.
Hence $\epsilon_*>10^{-10^{10^5}}$, as claimed.

\appendix
\section{Checking the flat replacement}\label{sec:cert}

We give the data for Proposition~\ref{prop:flat} so that the
computation can be reproduced independently. Number the eight-cycle
as in Section~\ref{sec:flat}. The centres are adjacent. One sees
$2,3,4,5,6$ and the other sees $6,7,0,1,2$. Call the exterior positions
terminals. Starting at vertex 0, the exterior arcs have lengths $3,3,2,3,3,3,2,3$ in terminals.
Successive arcs share their end terminal. Start numbering the
fourteen terminals at the beginning of arc 0.

The file \texttt{flat-d2834.json.gz} supplies 25,399 terms.
Each has a nonnegative integer numerator, a possibly empty list
of spokes to one new vertex and chords labelled 1 for equality
or 0 for inequality. An empty spoke list means no new vertex.
Each term can be drawn with at most one interior vertex. Indeed,
the chords do not cross and none separates two spokes. The faces of a polygon dissection form a tree
under adjacency across chords. The faces incident to any one
spoke endpoint form a subtree. Two such subtrees can be disjoint
only if some chord separates the endpoints. Pairwise intersecting
subtrees of a tree have a common vertex, giving the required face.

For each term take the four images under
$i\mapsto i,i+7,2-i,9-i$ modulo fourteen. These rotations and
reflections preserve admissibility. Give each image its numerator
divided by $4\cdot10^{11}$. Write $Z$ for the sum at five and
$V$ for the original wheel vector at five. In
$V-Z=\sum_p c_p E_p$ let $0$ denote the partition into singletons.
The exact calculation gives
\[
 4\cdot10^{11}c_0=4000000004,\qquad
 4\cdot10^{11}\left(c_0-\sum_{p\ne0}\max(0,-c_p)\right)=3999961748 .
\]
Thus after paying for all negative coordinates by complements
we have a positive reserve. Every replacement uses at most one
interior vertex.

The standalone checker generates the 30,537 proper noncrossing
partitions by rejecting crossing arcs at insertion. On each
corresponding pattern it expands all $2^{19}$ subsets of internal
edges, identifying the ends of every selected edge and using
the sign given by the parity of the subset size. A component
contributes five minus the number of distinct terminal names
on its spokes. The checker subtracts the supplied terms and their
images and inverts the triangular matrix of Lemma~\ref{lem:basis}.
The source bounds the integer ranges. With Python 3 and a C++20
compiler supporting 128-bit integers, run
\begin{verbatim}
g++ -O3 -std=c++20 audit_flat.cpp -o audit_flat
python3 export_flat.py | ./audit_flat
\end{verbatim}
The expected output is
\begin{verbatim}
30537 words, reserve 3999961748/400000000000
\end{verbatim}
The SHA-256 digest of the compressed data is
\par{\footnotesize\texttt{007fe0c1efe9c2afd55d0c5d445b42a7f426d683e8ac3314fa4a8d42240ee337}.}\par
The Lean proof separately verifies the expansion, coverage of
all boundary patterns, admissibility of the tests and the residual
identity. It does not assume the output of the standalone checker.

\clearpage
\section{Where to find the proofs in Lean}\label{sec:lean}

\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000092\&version=1}{\textbf{Palomar}
\texttt{PALOMAR-2026-12-23-000092 v1}}. Start with the
\href{https://github.com/kim-em/five-minus-epsilon/blob/main/lean/FiveMinus/Challenge.lean}{Comparator challenge file}.
It uses Mathlib's \texttt{SimpleGraph} and
\href{https://github.com/TauCetiProject/TauCeti/blob/main-2026-12-21/TauCeti/Combinatorics/SimpleGraph/Coloring/ChromaticPolynomial/Basic.lean}{Tau Ceti's \texttt{SimpleGraph.chromaticPolynomial}}.
The proof is deliberately
left blank in this file.

What does a verified Palomar entry tell you? Palomar checks that the
challenge compiles. Comparator checks that the
\href{https://github.com/kim-em/five-minus-epsilon/blob/main/lean/FiveMinus/Solution.lean}{solution}
proves exactly the same statement, allowing only the standard Lean
axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Once that check has passed, all you need to check yourself is that
the statement means what you think it does.

The one local definition is \texttt{IsPlanar}. It asks for distinct
vertex positions in $\mathbb R^2$ and simple arcs for the edges.
Reversing an edge reverses its arc. The interior of each arc avoids
the vertices and the interiors of all other edges.

Tau Ceti defines the chromatic polynomial by inclusion--exclusion.
The value at $n$ counts proper $n$-colourings, by
\texttt{SimpleGraph.\allowbreak eval\_chromaticPolynomial}.

\subsection*{Following the argument in Lean}

The names below omit the prefix \texttt{FiveMinus.} The left column
links back to the paper. Some rows give the ingredients of a proof
spread across several declarations. For instance, in
Lemma~\ref{lem:critical}, \texttt{all\_larger} runs the induction on the
number of edges and \texttt{localStep\_of\_flat} proves the induction
step using the flat replacement.

\begingroup
\small
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}l l p{.61\linewidth}@{}}
\toprule
Ref. & Result & Lean declarations\\
\midrule
\endhead
% Generated by sync_results.py from results.txt.
\hyperref[thm:main]{Thm.} & The theorem & {\footnotesize\texttt{chromaticPolynomial\_pos}} \\
\ref{lem:basis} & Boundary expansion & {\footnotesize\texttt{Filling.inclusion}}\newline {\footnotesize\texttt{Filling.word\_count}}\newline {\footnotesize\texttt{onPattern\_injective}} \\
\ref{lem:glue} & Gluing & {\footnotesize\texttt{Outside.Forests.chrom\_eq}}\newline {\footnotesize\texttt{RimExterior.Annulus.restrict}} \\
(\ref{eq:repeat}) & First repetition & {\footnotesize\texttt{repetition}} \\
\ref{def:reserve} & Reserve & {\footnotesize\texttt{HasReserve}} \\
\ref{lem:spend} & Spending the reserve & {\footnotesize\texttt{Qualitative.Template.eventually\_small}}\newline {\footnotesize\texttt{Patch.exists\_qualitativeWidth}} \\
\ref{prop:finite} & Finite unavoidability & {\footnotesize\texttt{qualitative\_of\_unavoidable}} \\
\ref{prop:area} & Linear area bound & {\footnotesize\texttt{Area.area\_le\_of\_no\_bounded\_reserve}} \\
\ref{def:critical} & Criticality & {\footnotesize\texttt{TestFamily.Critical}} \\
\ref{lem:extract} & Extraction & {\footnotesize\texttt{TestFamily.extract}}\newline {\footnotesize\texttt{Decomposition.extraction}} \\
\ref{lem:inherit} & Inheritance & {\footnotesize\texttt{TestFamily.Critical.restrict}}\newline {\footnotesize\texttt{PlaneMap.RotationSystem.Disc.Critical.cut}} \\
(\ref{eq:potential}) & Face weights & {\footnotesize\texttt{PlaneMap.RotationSystem.Disc.deficiency\_eq}}\newline {\footnotesize\texttt{Area.CriticalSkeleton.order\_add\_weight\_le}} \\
(\ref{eq:add}) & Additivity & {\footnotesize\texttt{PlaneMap.RotationSystem.Retained.Facial.filling\_score}} \\
\ref{lem:critical} & Critical area bound & {\footnotesize\texttt{PlaneMap.RotationSystem.all\_larger}}\newline {\footnotesize\texttt{localStep\_of\_flat}} \\
\ref{lem:four} & Four fives & {\footnotesize\texttt{four\_fives\_obstruction}}\newline {\footnotesize\texttt{PlaneMap.RotationSystem.Chart.noFourFives}} \\
\ref{lem:split} & Splitting & {\footnotesize\texttt{Split.Configuration.restrictions}} \\
(\ref{eq:split}) & Restoring the path & {\footnotesize\texttt{Split.Configuration.score\_eq}} \\
(\ref{eq:budget}) & Degree identity & {\footnotesize\texttt{Discharge.degree\_identity}} \\
(\ref{eq:saving}) & Savings & {\footnotesize\texttt{Discharge.LinkEmbedding.charge320}}\newline {\footnotesize\texttt{Discharge.DiscCounts.area320}} \\
(\ref{eq:contacts}) & Contact count & {\footnotesize\texttt{Discharge.DiscCounts.contact\_budget}} \\
\ref{prop:flat} & Flat replacement & {\footnotesize\texttt{Certificate.concrete\_partition\_identity}}\newline {\footnotesize\texttt{FlatHole.excluded}} \\
\S\ref{sec:width} & Explicit width & {\footnotesize\texttt{exactWidth\_formula}}\newline {\footnotesize\texttt{headline\_le\_exact}}\newline {\footnotesize\texttt{exact\_interval}} \\
(\ref{eq:norms}) & Mass and variation & {\footnotesize\texttt{Word.columnMass\_le}}\newline {\footnotesize\texttt{expansion\_variation}} \\
\bottomrule

\end{longtable}
\endgroup

Lean formulates some intermediate results just for the discs that
arise in the proof. In Lemma~\ref{lem:critical} the induction carries
an exterior drawing and the size bound $4(k+m)\le3L$. Indeed, for the
disc supplied by Section~\ref{sec:separator},
$4(k+m)=2(n+k+2)\le2(N+K+2)\le3L$. Taking a subgraph, passing
to a subdisc or identifying vertices preserves the vertex bound.
In Proposition~\ref{prop:flat} the formal argument applies the identity
directly to a critical witness.

For the common width in Proposition~\ref{prop:finite}, Lean takes
a minimum over finite lists encoding the boundary expansions.
For \eqref{eq:contacts} it counts excess contacts beyond two at all
interior vertices, including those of degree greater than five.
The variation estimate in \eqref{eq:norms} is applied after gluing
the exterior. The accompanying \texttt{PROOF.md} links the steps to
their source files. Running \texttt{lake env lean Audit.lean} checks
the names above and prints the axioms used by the final theorems and
the certificate identities.

\end{document}